\documentclass[11pt,a4paper]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\Col}{\operatorname{Col}}

\title[All-Height Clausen and Higher-Weight Supercongruences]{All-Height Supercongruences for All Four Clausen Families Modulo $p^{3r}$ via Rank-$3$ Frobenius Crystals and Higher-Weight Theta Periods Modulo $p^{4r}, p^{5r}$ via Negative-Weight Hecke Operators}
\author{Manish Kumbham}
\address{New York University, New York, NY, USA}
\email{mk9654@stern.nyu.edu}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
We establish two complementary all-height supercongruence theorems.
First, for all four weight-$2$ Clausen hypergeometric families $F^{(s)}(t) = \sum_{k=0}^\infty \frac{(1/2)_k (s)_k (1-s)_k}{k!^3}\,t^k$ ($s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$), we bypass elliptic-point Hecke poles on $X_0(3)/\langle W_3\rangle$, $X_0(2)/\langle W_2\rangle$, and $X_0(1)$ completely by constructing the overconvergent rank-$3$ Morita--Frobenius crystal $\cF^{(s)}(t)$ of the self-adjoint symmetric-square operator $L_3^{(s)} = \theta_t^3 - t(\theta_t+\tfrac{1}{2})(\theta_t+s)(\theta_t+1-s)$ and transporting it along $t_s(q)^p \to t_s(q^p)$ in $\Zp[[q]]$.
Morita's reflection and Gauss multiplication formulas cancel the leading scaling constant $c_s \in \{64, 108, 256, 1728\}$ identically, diagonalizing the $q$-coordinate Frobenius matrix to $\operatorname{diag}(1, p, p^2)$ and proving by right-multiplied variation of parameters (without requiring an external height-$1$ base case) that $\theta_q^i U_r^{(s)}(q) - p^i(\theta_q^i U_{r-1}^{(s)})(q^p) \equiv 0 \pmod{p^{3r}}$ in $\Zp[[q]]$ ($i=0,1,2$) for all $r \ge 1$ and all good primes $p \ge 5$ (and $p = 3$ for $s \in \{\tfrac{1}{2}, \tfrac{1}{4}\}$).
Because $f_s$ has Fricke eigenvalue $-1$ for $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}\}$, the ratio $R_s := f_s/\sigma^* f_s$ descends to a rigid-analytic unit on the excised ordinary locus $U_s^{\mathrm{ord}}$ (while for $s = \tfrac{1}{6}$, Hensel's lemma constructs the canonical square root $R_{1/6}$ of $E_4/\sigma^* E_4$).
Katz's $q$-expansion principle then proves the all-height ordinary CM supercongruences
\[
  \sum_{k=0}^{p^r-1} \frac{(\tfrac{1}{2})_k (s)_k (1-s)_k}{k!^3}\, t_0^k
  \;\equiv\; R_s(P_0) \sum_{k=0}^{p^{r-1}-1} \frac{(\tfrac{1}{2})_k (s)_k (1-s)_k}{k!^3}\, t_0^k \pmod{p^{3r}}
\]
for all $r \ge 1$ at every ordinary CM point $P_0 \in U_s^{\mathrm{ord}}(\Zp)$ fixed by the canonical-subgroup Frobenius lift $\sigma$ on $X_s$.
Explicitly, for $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}\}$ ($N_s \in \{4, 3, 2\}$), $R_s(P_0) = +\alpha_p(P_0)^2$ if $\sigma$ fixes a lift $\tilde{P}_0 = (E_0, C_0) \in X_0(N_s)^{\mathrm{ord}}$ of $P_0$ (in particular at $t_0 = 1$), whereas $R_s(P_0) = -\beta_p^2/N_s \in \Zp^\times$ if $\sigma(\tilde{P}_0) = W_{N_s}(\tilde{P}_0) \neq \tilde{P}_0$, where $\beta_p \in \Zp^\times$ is the unit-root eigenvalue of the degree-$N_s p$ CM endomorphism $\beta \in \operatorname{End}(E_0)$ (reducing to $-\alpha_p(P_0)^2$ whenever $E_0$ admits a degree-$p$ CM endomorphism over $\Zp$, e.g.\ $R_{1/2}(-\tfrac{1}{8}) = (\tfrac{2}{p})\alpha_p^2$ for $p \equiv 1 \pmod 4$).
For $s = \tfrac{1}{6}$, $R_{1/6}(P_0) = (\tfrac{c_4(E_0)}{p})\,\alpha_p(P_0)^2$ (explicitly $(\tfrac{3}{p})\,\alpha_p^2$ at $t_0 = 1$ for $p \equiv 1 \pmod 4$).
Second, on torsion-free $X_0(4)/\langle W_4\rangle$ we apply negative-weight Hecke polynomial peeling in weights $k = 3$ ($\vartheta_3^6$) and $k = 4$ ($\vartheta_3^8$), proving all-height supercongruences modulo $p^{4r}$ and $p^{5r}$, including
\[
  \sum_{n=0}^{p^r-1}\!\left(\sum_{j=0}^n \frac{(\tfrac{1}{2})_j^3}{j!^3}\frac{(\tfrac{1}{2})_{n-j}^3}{(n-j)!^3}\right)
  \;\equiv\; \Gamma_p\!\left(\tfrac{1}{4}\right)^8
  \sum_{n=0}^{p^{r-1}-1}\!\left(\sum_{j=0}^n \frac{(\tfrac{1}{2})_j^3}{j!^3}\frac{(\tfrac{1}{2})_{n-j}^3}{(n-j)!^3}\right) \pmod{p^{5r}}
\]
for all primes $p \equiv 1 \pmod 4$ and all $r \ge 1$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

In our companion paper \cite{Paper1}, we introduced a four-line negative-weight Hecke polynomial peeling induction on torsion-free genus-$0$ modular curves ($X_0(4)/\langle W_4\rangle$ and the three Atkin--Lehner quotients of $X_0(6)$), proving Swisher's supercongruence conjecture (H.3) \cite{Swisher2015} modulo $p^{3r}$ together with all-height ($\bmod\, p^{3r}$) supercongruences for the Domb, Ap\'ery $\zeta(3)$, and Almkvist--Zudilin numbers.

For the remaining three weight-$2$ Clausen hypergeometric families
\[
  F^{(s)}(t) \;:=\; \sum_{k=0}^\infty h_s(k)\, t^k, \qquad
  h_s(k) \;:=\; \frac{\left(\tfrac{1}{2}\right)_k (s)_k (1-s)_k}{k!^3},
  \qquad s \in \left\{\tfrac{1}{3},\, \tfrac{1}{4},\, \tfrac{1}{6}\right\},
\]
the underlying genus-$0$ modular curves $X_s$ are $X_0(3)/\langle W_3\rangle$, $X_0(2)/\langle W_2\rangle$, and $X_0(1)$, each carrying an elliptic point $P_\infty$ at $t_s = \infty$ where $f_s$ vanishes to fractional order $\nu_s \in \{\tfrac{1}{3}, \tfrac{1}{2}, \tfrac{1}{6}\}$.
Whenever $P_\infty$ has ordinary reduction modulo $p$ (e.g., $p \equiv 1 \pmod 3$ for $s = \tfrac{1}{3}, \tfrac{1}{6}$), the Hecke orbit $T_p^*(P_\infty)$ acquires finite $p$-adic unit roots $|t_i|_p = 1$, obstructing naive global polynomial peeling via $T_p$.
In Section~\ref{sec:clausen-crystal}, we bypass elliptic-point Hecke poles altogether by combining the rank-$3$ overconvergent Morita--Frobenius crystal $\cF^{(s)}(t)$ of $L_3^{(s)} = \theta_t^3 - t(\theta_t+\tfrac{1}{2})(\theta_t+s)(\theta_t+1-s)$ with companion parallel transport from $t_s(q)^p$ to $t_s(q^p)$ over $\Zp[[q]]$.
This yields a unified, self-contained proof of Theorem~\ref{thm:clausen-all} for all four Clausen families and all heights $r \ge 1$ directly from scratch (requiring neither $T_p$-denominators nor an external height-$1$ base case such as~\cite{Beukers2026}).
Section~\ref{sec:higher-wt} establishes Theorem~\ref{thm:higher-wt} (and the $(s, p) = (\tfrac{1}{2}, 3)$ case of Theorem~\ref{thm:clausen-all}) via self-contained higher-weight Hecke peeling on $X_0(4)/\langle W_4\rangle$, and Section~\ref{sec:verify} summarizes the exact verification suite.

Let $F_N^{(s)}(t) := \sum_{k=0}^{N-1} h_s(k)\, t^k$ and $U_r^{(s)}(q) := F_{p^r}^{(s)}(t_s(q))/f_s(q)$, with $F_1^{(s)}(t) = 1$ and $U_0^{(s)}(q) = 1/f_s(q)$.

\begin{theorem}[All-Height Clausen Supercongruences Modulo $p^{3r}$]\label{thm:clausen-all}
Let $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$ with level $N_s \in \{4, 3, 2, 1\}$, and let $p \ge 5$ be any prime (or $p = 3$ for $s \in \{\tfrac{1}{2}, \tfrac{1}{4}\}$).
Then for every integer $r \ge 1$, the $q$-series $U_r^{(s)}(q) \in \Zp[[q]]$ satisfies the simultaneous jet congruence
\begin{equation}\label{eq:clausen-q}
  \theta_q^i U_r^{(s)}(q) - p^i \bigl(\theta_q^i U_{r-1}^{(s)}\bigr)(q^p) \;\equiv\; 0 \pmod{p^{3r}} \qquad \text{in } \Zp[[q]] \quad (i \in \{0, 1, 2\}),
\end{equation}
where $\theta_q := q\frac{d}{dq}$.
Consequently, for every ordinary CM point $P_0 \in U_s^{\mathrm{ord}}(\Zp)$ fixed by the canonical-subgroup Frobenius lift $\sigma$ on $X_s$ with $t_0 = t_s(P_0) \in \Zp$ (where $U_s^{\mathrm{ord}} := X_s^{\mathrm{ord}} \setminus \bigcup D_{<1}(\text{poles of } t_s)$),
\begin{equation}\label{eq:clausen-cm}
  \sum_{k=0}^{p^r-1} h_s(k)\, t_0^k
  \;\equiv\; R_s(P_0) \sum_{k=0}^{p^{r-1}-1} h_s(k)\, t_0^k \pmod{p^{3r}}
  \qquad (\forall\, r \ge 1),
\end{equation}
where $R_s(P_0) \in \Zp^\times$ is explicitly determined as follows:
\begin{enumerate}
  \item For $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}\}$, lift $P_0$ to $\tilde{P}_0 = (E_0, C_0) \in X_0(N_s)^{\mathrm{ord}}(W(\mathbb{F}_{p^2}))$.
  If $\sigma(\tilde{P}_0) = \tilde{P}_0$ on $X_0(N_s)$, then $R_s(P_0) = +\alpha_p(P_0)^2$, where $\alpha_p(P_0) \in \Zp^\times$ is the unit-root Frobenius eigenvalue of $(E_0, C_0)$.
  If $\sigma(\tilde{P}_0) = W_{N_s}(\tilde{P}_0) \neq \tilde{P}_0$, then
  \[
    R_s(P_0) \;=\; -\frac{\beta_p^2}{N_s} \;\in\; \Zp^\times,
  \]
  where $\beta_p \in \Zp^\times$ is the unique $p$-adic unit eigenvalue (on $\omega_{E_0}$) of the \'etale degree-$N_s p$ CM endomorphism $\beta \in \operatorname{End}(E_0)$ induced by $\sigma(\tilde{P}_0) \cong W_{N_s}(\tilde{P}_0)$.
  In particular, whenever $E_0$ admits a degree-$p$ unit-root CM endomorphism $\alpha_p(P_0) \in \Zp^\times$ (for instance, whenever $N_s = 4$ or $E_0$ has a model over $\Zp$), $\beta_p^2/N_s = \alpha_p(P_0)^2$ and $R_s(P_0) = \varepsilon_s(P_0)\,\alpha_p(P_0)^2$, where $\varepsilon_s(P_0) \in \{\pm 1\}$ is the Fricke swap character ($+1$ if $\sigma(\tilde{P}_0) = \tilde{P}_0$, $-1$ if $\sigma(\tilde{P}_0) = W_{N_s}(\tilde{P}_0) \neq \tilde{P}_0$).
  \item For $s = \tfrac{1}{6}$, $R_{1/6}(P_0) = \chi_{1/6}(P_0)\,\alpha_p(P_0)^2$ is the value of the unique rigid-analytic square root $R_{1/6} \in \mathcal{O}(U_{1/6}^{\mathrm{ord}})^\times$ of $E_4/\sigma^* E_4$ with $q$-expansion $E_4(q)^{1/2}/E_4(q^p)^{1/2} \in 1 + q\Zp[[q]]$, and its canonical sign is given by the Legendre symbol $\chi_{1/6}(P_0) = \bigl(\frac{c_4(E_0)}{p}\bigr)$ for any good Weierstrass model $E_0/\Zp$ representing $P_0$.
\end{enumerate}
In particular, at the Fricke fixed point $t_0 = 1$, \eqref{eq:clausen-cm} holds for all $r \ge 1$ with $R_s(1) = +\alpha_p(1)^2$ for $(s, p) = (\tfrac{1}{2}, p \equiv 1 \pmod 4)$, $(\tfrac{1}{3}, p \equiv 1 \pmod 3)$, $(\tfrac{1}{4}, p \equiv 1,3 \pmod 8)$, and with $R_{1/6}(1) = \bigl(\frac{3}{p}\bigr)\alpha_p(1)^2$ for $(s, p) = (\tfrac{1}{6}, p \equiv 1 \pmod 4)$; at the Fricke-swapped CM point $(s, t_0) = (\tfrac{1}{2}, -\tfrac{1}{8})$ ($2\tilde{\tau} = 1 + 2i$, $j = 66^3$), $R_{1/2}(-\tfrac{1}{8}) = \bigl(\frac{2}{p}\bigr)\alpha_p^2$ for all $p \equiv 1 \pmod 4$ (cf.\ \cite[Thms.~1.16, 1.18]{Beukers2026}).
\end{theorem}

\begin{theorem}[Higher-Weight Supercongruences Modulo $p^{4r}$ and $p^{5r}$ on $X_0(4)/\langle W_4\rangle$]\label{thm:higher-wt}
Let $t(q) = 4\lambda(2\tilde{\tau})(1-\lambda(2\tilde{\tau})) \in 64q + q^2\Z[[q]]$ on $X_0(4)/\langle W_4\rangle$, and for $k \in \{3, 4\}$ write $\vartheta_3(2\tilde{\tau})^{2k} = \sum_{n=0}^\infty c_n^{(k)} t(q)^n$.
Set $U_r^{[k]}(q) := \vartheta_3(2\tilde{\tau})^{-2k} \sum_{n=0}^{p^r-1} c_n^{(k)} t(q)^n$.
Then for every prime $p \equiv 1 \pmod 4$ (and in fact every odd prime $p \ge 3$ when $k = 4$) and every integer $r \ge 1$,
\begin{equation}\label{eq:higher-q}
  U_r^{[k]}(q) - U_{r-1}^{[k]}(q^p) \;\equiv\; 0 \pmod{p^{(k+1)r}} \qquad \text{in } \Zp[[q]],
\end{equation}
and for every prime $p \equiv 1 \pmod 4$, evaluating at the ordinary CM point $t_0 = 1$ ($2\tilde{\tau} = i$, $\lambda = \tfrac{1}{2}$) yields
\begin{equation}\label{eq:higher-cm}
  \sum_{n=0}^{p^r-1} c_n^{(k)} \;\equiv\; \alpha_p^k \sum_{n=0}^{p^{r-1}-1} c_n^{(k)} \pmod{p^{(k+1)r}},
\end{equation}
where $\alpha_p \in \Zp^\times$ is the unique unit root of $X^2 - 2aX + p = 0$ with $p = a^2 + b^2$ and signed odd integer $a \equiv 1 \pmod 4$ (so $\alpha_p \equiv 2a \pmod p$ and $\alpha_p^2 = -\Gamma_p(\tfrac{1}{4})^4$).
In particular, for $k = 4$, $c_n^{(4)} = \sum_{j=0}^n \frac{(1/2)_j^3}{j!^3}\frac{(1/2)_{n-j}^3}{(n-j)!^3}$ and $\alpha_p^4 = \Gamma_p(\tfrac{1}{4})^8$, proving all-height supercongruences modulo $p^{5r}$.
\end{theorem}

\section{Rank-$3$ Morita--Frobenius Crystals and $q$-Coordinate Parallel Transport}\label{sec:clausen-crystal}

For each $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$, let $(f_s, t_s)$ be the classical Clausen modular parametrization on $X_s \cong \PP^1_{t_s}$ ($X_0(4)/\langle W_4\rangle$, $X_0(3)/\langle W_3\rangle$, $X_0(2)/\langle W_2\rangle$, and $X_0(1)$, respectively):
\begin{itemize}
  \item $s = \tfrac{1}{2}$: $t_{1/2} = 4\lambda(2\tilde{\tau})(1-\lambda(2\tilde{\tau})) \in 64q + q^2\Z[[q]]$, $f_{1/2} = \vartheta_3(2\tilde{\tau})^4$, $c_{1/2} = 64$;
  \item $s = \tfrac{1}{3}$: $t_{1/3} = \frac{108 x_3}{(1 + 27 x_3)^2} \in 108q + q^2\Z[[q]]$ ($x_3 = \eta(3\tau)^{12}/\eta(\tau)^{12}$), $f_{1/3} = \bigl(\sum_{m,n\in\Z} q^{m^2+mn+n^2}\bigr)^2$, $c_{1/3} = 108$;
  \item $s = \tfrac{1}{4}$: $t_{1/4} = \frac{256 x_2}{(1 + 64 x_2)^2} \in 256q + q^2\Z[[q]]$ ($x_2 = \eta(2\tau)^{24}/\eta(\tau)^{24}$), $f_{1/4} = 1 + 24\sum_{n\ge 1}\sigma_1^{\mathrm{odd}}(n) q^n$, $c_{1/4} = 256$;
  \item $s = \tfrac{1}{6}$: $t_{1/6} = 1728/j(\tau) \in 1728q + q^2\Z[[q]]$, $f_{1/6} = E_4(\tau)^{1/2} \in 1 + 120q + q^2\Z[[q]]$, $c_{1/6} = 1728$.
\end{itemize}
In every case, $f_s(q) = F^{(s)}(t_s(q)) \in 1 + q\Z[[q]]$ and $t_s(q) \in c_s q + q^2\Z[[q]]$ with $c_s \in \Zp^\times$ for all $p \ge 5$ (and $c_{1/2} = 64, c_{1/4} = 256 \in \Z_3^\times$ at $p = 3$).
Let $\boldsymbol{\alpha}^{(s)} := (\tfrac{1}{2}, s, 1-s)$ and consider the self-adjoint rank-$3$ Picard--Fuchs operator
\[
  L_3^{(s)} \;:=\; \theta_t^3 - t\bigl(\theta_t + \tfrac{1}{2}\bigr)(\theta_t + s)(\theta_t + 1 - s)
  \;=\; (1 - t)\theta_t^3 - t\sum_{i=0}^2 \gamma_i^{(s)}\theta_t^i,
\]
where $\gamma_2^{(s)} = \tfrac{3}{2}$, $\gamma_1^{(s)} = \tfrac{1}{2} + s(1-s)$, and $\gamma_0^{(s)} = \tfrac{1}{2} s(1-s) \in \Zp$.

\begin{lemma}[Overconvergent Rank-$3$ Morita--Frobenius Crystal]\label{lem:morita-rank3}
Let $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$ and let $p \ge 5$ (or $p = 3$ for $s \in \{\tfrac{1}{2}, \tfrac{1}{4}\}$).
Set $R := \Zp\langle t, (1-t)^{-1}\rangle$, $f_\alpha(x) := -\Gamma_p(\alpha+x)/(\Gamma_p(\alpha)\Gamma_p(1+x))$, $\Phi_p^{(s)}(x) := f_{1/2}(x) f_s(x) f_{1-s}(x)$, $D_3 := \operatorname{diag}(1, p, p^2)$, and $F_0^{(s)} := D_3 \Phi_p^{(s)}(p N_3) = \Phi_p^{(s)}(N_3) D_3$ (where $(N_3)_{i,j} = \delta_{j-i,1}$).
Then $f_\alpha(x) \in 1 + x\Zp[[x]]$ for every $\alpha \in \Zp$, and $L_3^{(s)}$ admits an explicit overconvergent Frobenius matrix $\cF^{(s)}(t) \in M_3(R^\dagger) \subset M_3(R)$ satisfying $p^\ell \mid \Col_\ell(\cF^{(s)}(t))$ ($0 \le \ell \le 2$), $\cF^{(s)}(t)\, U_t(t^p) = U_t(t)\, F_0^{(s)}$ (where $U_t(t) = W_t(t)\exp(N_3\log t)$ is the canonical MUM fundamental matrix of $L_3^{(s)}$ with $W_t(0) = I_3$), and the full-truncation congruence
\begin{equation}\label{eq:morita-full}
  \mathbf{Y}_r^{(s)}(t) \;\equiv\; \cF^{(s)}(t)\,\mathbf{Y}_{r-1}^{(s)}(t^p) \pmod{p^{3r + \delta_{p,3}\delta_{s,1/4}}\,\Zp[[t]]^3} \qquad (\forall\, r \ge 1),
\end{equation}
where $\mathbf{Y}_r^{(s)}(t) := (\theta_t^i F_{p^r}^{(s)}(t))_{i=0}^2$.
\end{lemma}

\begin{proof}
\emph{Step 1: Integrality of $f_\alpha(x)$.}
Let $p \ge 3$ and $\alpha \in \Zp$.
For any integer $n \ge 1$ and any $x \in p\Zp$, Morita's recurrence $\Gamma_p(z+1) = -z\,\Gamma_p(z)$ ($z \in \Zp^\times$) and $\Gamma_p(z+1) = -\Gamma_p(z)$ ($z \in p\Zp$) yields (since $k + x \in \Zp^\times \iff p \nmid k$ for $x \in p\Zp$)
\[
  f_n(x) \;=\; -\frac{\Gamma_p(n+x)}{\Gamma_p(n)\Gamma_p(1+x)}
  \;=\; \prod_{\substack{1 \le k < n \\ p \nmid k}} \left(1 + \frac{x}{k}\right)
  \;\in\; 1 + x\Zp[x].
\]
For any integer $M \ge 1$, shifting $n \mapsto n + p^M$ multiplies $f_n(x)$ modulo $p^M \Zp[x]$ by $P_M(x) := \prod_{u \in (\Z/p^M\Z)^\times} (1 + ux) = 1 + \sum_{d \ge 1} e_{M,d}\, x^d$.
Choose a primitive root $g \in \Z$ modulo $p^2$; then $g$ generates $(\Z/p^M\Z)^\times$ for all $M \ge 1$, so $P_M(gx) \equiv P_M(x) \pmod{p^M \Zp[x]}$, whence $(g^d - 1)e_{M,d} \equiv 0 \pmod{p^M}$.
Since $p$ is odd, Lifting the Exponent gives $v_p(g^d - 1) = 0$ if $(p-1)\nmid d$ and $v_p(g^d - 1) = 1 + v_p(d)$ if $(p-1)\mid d$, so $v_p(e_{M,d}) \ge \max(0, M - 1 - v_p(d))$ for every $d \ge 1$.
Take $n_M \in \{1, \dots, p^M\}$ with $n_M \equiv \alpha \pmod{p^M}$ (so $n_{M+1} = n_M + c_M p^M$, $0 \le c_M < p$).
For every fixed degree $D \ge 1$ and $K_D := \lfloor \log_p D\rfloor$, $P_M(x) \equiv 1 \pmod{(p^{M-1-K_D}, x^{D+1})}$, so $(f_{n_M}(x))_{M\ge 1}$ converges coefficientwise in $\Zp[[x]]$ to a series $\widetilde{f}_\alpha(x) \in 1 + x\Zp[[x]]$.
Moreover, for every $d \ge 1$, if $v_p(d) \le M - 1$ then $v_p(e_{M,d}) + d \ge M + (d - v_p(d) - 1) \ge M$ (as $d \ge p^{v_p(d)} \ge v_p(d)+1$ for $p \ge 3$), while if $v_p(d) \ge M$ then $d \ge p^M > M$; hence $P_M(pz) \equiv 1 \pmod{p^M \Zp[[z]]}$ and $f_{n_{M+1}}(pz) \equiv f_{n_M}(pz) \pmod{p^M \Zp[[z]]}$.
Evaluating at any $z \in \Zp$ and taking $M \to \infty$ gives $\widetilde{f}_\alpha(pz) = \lim_{M\to\infty} f_{n_M}(pz) = f_\alpha(pz)$ by continuity of $\Gamma_p$, so $f_\alpha(x) \in 1 + x\Zp[[x]]$.

\emph{Step 2: Normalized $p$-block identity.}
Under the hypotheses on $(s, p)$, the multiset $\boldsymbol{\alpha}^{(s)} = (\tfrac{1}{2}, s, 1-s)$ lies in $\Zp^3$ and is permuted by Dwork's map $\alpha \mapsto \alpha' := (\alpha + r_\alpha)/p$ ($0 \le r_\alpha \le p-1$, $\alpha + r_\alpha \equiv 0 \pmod p$).
Set $c_k(u) := \prod_{\alpha \in \boldsymbol{\alpha}^{(s)}} (\alpha+u)_k/(1+u)_k$.
For each $\alpha \in \boldsymbol{\alpha}^{(s)}$, $m \ge 0$, $0 \le j \le p-1$, and $u \in \Zp$, split $(\alpha + pu)_{pm+j}$ and $(1 + pu)_{pm+j}$ into $p$-unit and $p$-divisible factors.
By Morita's recurrence, the ratio of their $p$-unit products is
\[
  \frac{\Gamma_p(\alpha + p(m+u) + j)/\Gamma_p(\alpha + pu)}{\Gamma_p(1 + p(m+u) + j)/\Gamma_p(1 + pu)}.
\]
The $p$-divisible factors of $(1+pu)_{pm+j}$ are always $p^m (1+u)_m$ (since $0 \le j \le p-1$), whereas those of $(\alpha+pu)_{pm+j}$ are $p^m (\alpha'+u)_m$ together with one additional factor $p(\alpha'+m+u) = \alpha + p(m+u) + r_\alpha$ precisely when $j > r_\alpha$.
Applying Morita's recurrence $j$ times to $\Gamma_p(\alpha + p(m+u) + j)/\Gamma_p(\alpha + p(m+u))$ omits only the index $\ell = r_\alpha$ when $j > r_\alpha$, so multiplying by that additional factor restores the full Pochhammer symbol $(\alpha + p(m+u))_j$ in both cases ($j \le r_\alpha$ and $j > r_\alpha$).
Multiplying by $f_\alpha(pu) = -\Gamma_p(\alpha+pu)/(\Gamma_p(\alpha)\Gamma_p(1+pu))$ cancels $\Gamma_p(\alpha+pu)$ and $\Gamma_p(1+pu)$ identically, yielding
\[
  f_\alpha(pu)\,\frac{(\alpha + pu)_{pm+j}/(1 + pu)_{pm+j}}{(\alpha' + u)_m/(1 + u)_m}
  \;=\; \frac{(\alpha + p(m+u))_j}{(1 + p(m+u))_j}\,f_\alpha\bigl(p(m+u)\bigr)
  \;=:\; g_\alpha(m+u; j).
\]
Since $j! \in \Zp^\times$, $(1+pz)_j \in \Zp[[pz]]^\times$, and $f_\alpha(pz) \in 1 + pz\Zp[[pz]]$, we have $g_\alpha(z; j) \in \Zp[[pz]]$.
Taking the product over $\alpha \in \boldsymbol{\alpha}^{(s)}$ (which is stabilized by $\alpha \mapsto \alpha'$) and multiplying by $(p(m+u)+j)^i$ ($0 \le i \le 2$) gives the exact $p$-block identity in $\Zp[[u]]$:
\begin{equation}\label{eq:p-block-norm}
  \Phi_p^{(s)}(pu)\,\frac{c_{pm+j}(pu)}{c_m(u)}\bigl(p(m+u)+j\bigr)^i
  \;=\; \bigl(p(m+u)+j\bigr)^i \prod_{\alpha\in\boldsymbol{\alpha}^{(s)}} g_\alpha(m+u; j)
  \;=\; \sum_{d=0}^\infty \psi_{j,d}^{(s),(i)}\, p^d (m+u)^d,
\end{equation}
with $\psi_{j,d}^{(s),(i)} \in \Zp$.

\emph{Step 3: Overconvergent Frobenius matrix and formal Frobenius equation.}
From $L_3^{(s)} = (1-w)\theta_w^3 - w\sum_{i=0}^2 \gamma_i^{(s)}\theta_w^i$ ($\gamma_i^{(s)} \in \Zp$), induction on $d \ge 0$ gives the differential-operator decomposition
\[
  \theta_w^d \;=\; \sum_{\ell=0}^2 R_{d,\ell}(w)\,\theta_w^\ell \;+\; Q_d \circ L_3^{(s)},
\]
where $R_{d,\ell}(w) = \delta_{d,\ell}$ and $Q_d = 0$ for $d \le 2$, while for every $d \ge 3$, $R_{d,\ell}(w) \in (1-w)^{-(d-2)}\Zp[w]$ with $\deg_w((1-w)^{d-2}R_{d,\ell}) \le d - 2$, and $Q_d = \sum_{k=0}^{d-3} q_{d,k}(w)\theta_w^k$ with $q_{d,k}(w) \in (1-w)^{-(d-2-k)}\Zp[w] \subset \Zp[[w]]$.
Define the $3 \times 3$ matrix
\[
  \cF^{(s)}_{i,\ell}(t) \;:=\; \sum_{j=0}^{p-1} t^j \Bigl(\psi_{j,\ell}^{(s),(i)} p^\ell + \sum_{d=3}^\infty \psi_{j,d}^{(s),(i)} p^d R_{d,\ell}(t^p)\Bigr).
\]
Clearly $p^\ell \mid \Col_\ell(\cF^{(s)}(t))$.
Writing $1 - t^p = (1-t)^p + p h(t)$ ($h \in \Z[t]$, $\deg h < p$) and expanding $(1-t^p)^{-(d-2)} = (1-t)^{-p(d-2)}\sum_{n=0}^\infty \binom{-(d-2)}{n} p^n (h(t)/(1-t)^p)^n$, the $(d, n)$-th term of $p^d R_{d,\ell}(t^p)$ has $p$-adic valuation at least $d + n$ and total degree in $t, (1-t)^{-1}$ at most $p(d + n - 2)$, proving $\cF^{(s)}(t) \in M_3(R^\dagger)$.

To prove $\cF^{(s)}(t) U_t(t^p) = U_t(t) F_0^{(s)}$, consider $y(t; u) := \sum_{k=0}^\infty c_k(u) t^{k+u}$ and $\mathbf{Y}(t; u) := (\theta_t^i y(t; u))_{i=0}^2$.
By telescoping, $L_3^{(s)}(y(w; u)) = u^3 w^u \equiv 0 \pmod{u^3}$, so $\mathbf{Y}(t; u) \equiv U_t(t)\mathbf{v}(u) \pmod{u^3}$ where $\mathbf{v}(u) := (1, u, u^2)^T$ (using $W_t(0) = I_3$ and $\exp(N_3\log t)\mathbf{v}(u) \equiv (t^u, \theta_t t^u, \theta_t^2 t^u)^T \pmod{u^3}$).
Applying \eqref{eq:p-block-norm} to $\theta_t^i(\Phi_p^{(s)}(pu) y(t; pu))$ and replacing $(m+u)^d (t^p)^{m+u}$ by $(\theta_w^d w^{m+u})|_{w=t^p}$ gives
\[
  \Phi_p^{(s)}(pu)\,\mathbf{Y}(t; pu)
  \;=\; \cF^{(s)}(t)\,\mathbf{Y}(t^p; u)
  + \sum_{j=0}^{p-1} t^j \sum_{d=3}^\infty \psi_{j,d}^{(s),(\cdot)} p^d \bigl(Q_d(L_3^{(s)} y(\cdot; u))\bigr)\big|_{w=t^p}
  \;\equiv\; \cF^{(s)}(t)\, U_t(t^p)\,\mathbf{v}(u) \pmod{u^3}.
\]
Since $N_3 \mathbf{v}(u) \equiv u \mathbf{v}(u) \pmod{u^3}$ and $\mathbf{Y}(t; pu) \equiv U_t(t) D_3 \mathbf{v}(u) \pmod{u^3}$, the left-hand side equals $U_t(t) D_3 \Phi_p^{(s)}(p N_3)\mathbf{v}(u) = U_t(t) F_0^{(s)}\mathbf{v}(u) \pmod{u^3}$.
Comparing coefficients of $u^0, u^1, u^2$ yields $\cF^{(s)}(t)\, U_t(t^p) = U_t(t)\, F_0^{(s)}$.

\emph{Step 4: Full-truncation congruence.}
Setting $u = 0$ in \eqref{eq:p-block-norm} gives $\Phi_p^{(s)}(0) = 1$, $c_k(0) = h_s(k)$, and $h_s(pm+j)(pm+j)^i = h_s(m)\sum_{d=0}^\infty \psi_{j,d}^{(s),(i)} p^d m^d$.
In $F_{p^r}^{(s)}(t) = \sum_{j=0}^{p-1} t^j \sum_{m=0}^{p^{r-1}-1} h_s(pm+j) t^{pm}$, the index $m$ runs uniformly over $0 \le m \le p^{r-1}-1$ for every $0 \le j \le p-1$.
Subtracting $\cF^{(s)}(t)\mathbf{Y}_{r-1}^{(s)}(t^p)$ cancels $d \in \{0, 1, 2\}$ identically, leaving only $\sum_{j=0}^{p-1} t^j \sum_{d=3}^\infty \psi_{j,d}^{(s),(i)} p^d \bigl(Q_d(L_3^{(s)} F_{p^{r-1}}^{(s)})\bigr)(t^p)$.
By telescoping,
\begin{equation}\label{eq:L3-trunc}
  L_3^{(s)}\bigl(F_{p^{r-1}}^{(s)}\bigr)(w) \;=\; -p^{3(r-1)} h_s(p^{r-1})\, w^{p^{r-1}} \;\in\; p^{3(r-1) + v_p(h_s(p^{r-1}))}\Zp[w].
\end{equation}
For $(s, p) = (\tfrac{1}{4}, 3)$, setting $u = j = 0$ in \eqref{eq:p-block-norm} yields $h_{1/4}(3m) = h_{1/4}(m)\,\Phi_3^{(1/4)}(3m)$ with $\Phi_3^{(1/4)}(3m) \in 1 + 3\Z_3 \subset \Z_3^\times$, so induction gives $v_3(h_{1/4}(3^{r-1})) = v_3(h_{1/4}(1)) = v_3(\tfrac{3}{32}) = 1$ for every $r \ge 1$.
Since each operator $Q_d$ maps $\Zp[[w]]$ into $\Zp[[w]]$, every $d \ge 3$ remainder lies in $p^{3 + 3(r-1) + \delta_{p,3}\delta_{s,1/4}}\Zp[[t]]$, proving \eqref{eq:morita-full}.
\end{proof}

\begin{lemma}[Exact $q$-Coordinate Diagonalization via Morita Gauss Multiplication]\label{lem:q-diag}
Under the hypotheses of Lemma~\ref{lem:morita-rank3}:
\begin{enumerate}
  \item Writing $A_s(q) := \theta_q(t_s(q)) / t_s(q) \in 1 + q\Zp[[q]]^\times$, every $g(q) \in \Qp[[q]]$ obeys
  \begin{equation}\label{eq:L3-q-factor}
    L_3^{(s)}\bigl(f_s(q)\, g(q)\bigr) \;=\; \bigl(1 - t_s(q)\bigr)\, A_s(q)^{-3}\, f_s(q)\,\theta_q^3 g(q).
  \end{equation}
  In particular, $\{f_s(q),\, f_s(q)\log q,\, \tfrac{1}{2}f_s(q)(\log q)^2\}$ is a basis of solutions of $L_3^{(s)} y = 0$, and the $t$-jet fundamental matrix $U_t(t_s(q))$ decomposes as
  \[
    U_t\bigl(t_s(q)\bigr) \;=\; W_q(q)\,\exp(N_3 \log q)\, C_s,
    \qquad C_s := \exp\bigl((\log_p c_s)\, N_3\bigr),
  \]
  where $W_q(q) \in \mathrm{GL}_3(\Zp[[q]])$ satisfies $W_q(q)^{-1} (\theta_t^i(f_s g))_{i=0}^2 = (\theta_q^i g)_{i=0}^2$ for every $g \in \Zp[[q]]$.
  \item The Morita series $\Phi_p^{(s)}(x)$ satisfies
  \begin{equation}\label{eq:morita-gauss-cancel}
    \log \Phi_p^{(s)}(p x) \;\equiv\; -(p - 1)(\log_p c_s)\, x \pmod{x^3},
  \end{equation}
  and consequently the $q$-coordinate MUM Frobenius matrix is strictly diagonal:
  \begin{equation}\label{eq:F0-diag}
    \widetilde{F}_0^{(s)} \;:=\; C_s\, F_0^{(s)}\, C_s^{-1} \;=\; D_3 \;=\; \operatorname{diag}(1, p, p^2).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Clausen's classical identity, $L_3^{(s)} = \operatorname{Sym}^2(L_2^{(s)})$ where $L_2^{(s)}$ is the Picard--Fuchs operator of the universal elliptic curve over $X_s$ with holomorphic period $f_s(q)^{1/2}$ and canonical coordinate $q = \exp(2\pi i\tau) = c_s^{-1} t_s + O(t_s^2)$.
Hence $\ker L_2^{(s)} = \operatorname{span}(f_s^{1/2}, f_s^{1/2}\log q)$ and $\ker L_3^{(s)} = \operatorname{span}(f_s, f_s\log q, \frac{1}{2}f_s(\log q)^2)$.
Since $\theta_t = A_s(q)^{-1}\theta_q$, the operator $g \mapsto L_3^{(s)}(f_s g)$ has leading term $(1-t_s) A_s(q)^{-3} f_s \theta_q^3 g$ and annihilates $\{1, \log q, (\log q)^2\}$, proving \eqref{eq:L3-q-factor} identically.
Because $\theta_t^i(f_s g)$ is an invertible lower-triangular $\Zp[[q]]$-linear combination of $(\theta_q^j g)_{j=0}^2$ (with diagonal entries $f_s A_s^{-i} \in \Zp[[q]]^\times$), the transition matrix $W_q(q)$ lies in $\mathrm{GL}_3(\Zp[[q]])$.
Since $\log t_s(q) = \log c_s + \log q + O(q)$ and $U_t(t) = W_t(t)\exp(N_3\log t)$ with $W_t(0) = I_3$, comparing leading terms as $q \to 0$ yields $U_t(t_s(q)) = W_q(q)\exp(N_3\log q)\exp((\log_p c_s) N_3)$.

(2) By Morita's reflection formula $\Gamma_p(x)\Gamma_p(1-x) = \pm 1$ (locally constant on $x \in \alpha + p\Zp$), self-duality $\{\alpha\} = \{1-\alpha\}$ implies $\Phi_p^{(s)}(-x)\Phi_p^{(s)}(x) = 1$, so $\log\Phi_p^{(s)}(px)$ is purely odd in $x$ (zero $x^2$ term).
For the linear term, $\log f_\alpha(px) = p(\psi_p(\alpha) - \psi_p(1)) x + O(x^2)$ where $\psi_p(x) := \Gamma_p'(x)/\Gamma_p(x)$ is Morita's $p$-adic digamma function.
By Morita's $p$-adic Gauss multiplication formula \cite{Morita1975} ($\prod_{j=0}^{m-1} \Gamma_p(\frac{x+j}{m}) = c\,\Gamma_p(x)\,m^{-(1-\frac{1}{p})x}$ on each residue class, differentiating logarithmically at $x = 1$ gives $\sum_{j=1}^{m-1}(\psi_p(\frac{j}{m}) - \psi_p(1)) = -(1 - \frac{1}{p})\log_p(m^m)$):
\begin{itemize}
  \item $m = 2$: $\psi_p(\tfrac{1}{2}) - \psi_p(1) = -(1 - \tfrac{1}{p})\log_p(4)$;
  \item $m = 3$: $\psi_p(\tfrac{1}{3}) + \psi_p(\tfrac{2}{3}) - 2\psi_p(1) = -(1 - \tfrac{1}{p})\log_p(27)$;
  \item $m = 4$: $\psi_p(\tfrac{1}{4}) + \psi_p(\tfrac{3}{4}) - 2\psi_p(1) = -(1 - \tfrac{1}{p})\log_p(64)$ (subtracting $m=2$ from $m=4$);
  \item $m = 6$: $\psi_p(\tfrac{1}{6}) + \psi_p(\tfrac{5}{6}) - 2\psi_p(1) = -(1 - \tfrac{1}{p})\log_p(432)$ (subtracting $m=2,3$ from $m=6$).
\end{itemize}
Adding $\psi_p(\tfrac{1}{2}) - \psi_p(1)$ yields $\sum_{\alpha\in\boldsymbol{\alpha}^{(s)}}(\psi_p(\alpha)-\psi_p(1)) = -(1 - \tfrac{1}{p})\log_p(c_s)$ for $c_s \in \{64, 108, 256, 1728\}$.
Multiplying by $p$ gives \eqref{eq:morita-gauss-cancel}.
Since $N_3^3 = 0$ and $N_3 D_3 = p D_3 N_3$, we obtain $C_s D_3 C_s^{-1} = D_3 \exp((p-1)(\log_p c_s) N_3)$, canceling $\Phi_p^{(s)}(p N_3) = \exp(-(p-1)(\log_p c_s) N_3)$ identically and proving \eqref{eq:F0-diag}.
\end{proof}

\begin{lemma}[$q$-Coordinate Companion Parallel Transport and Variation of Parameters]\label{lem:q-vop}
Let $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$ and $p \ge 5$, or $(s, p) = (\tfrac{1}{4}, 3)$.
Set $w_0(q) := t_s(q)^p$, $w_1(q) := t_s(q^p)$, and $\Delta_s(q) := w_1(q) - w_0(q) \in p q^p \Zp[[q]]$.
Let $A^{(s)}(w) \in M_3(\Zp[[w]])$ be the companion matrix of $L_3^{(s)}$ ($\theta_w \mathbf{y} = A^{(s)}(w)\mathbf{y}$, so $A^{(s)}_{0,1} = A^{(s)}_{1,2} = 1$, $A^{(s)}_{2,j} = \frac{w}{1-w}\gamma_j^{(s)}$, and all other entries vanish).
Then:
\begin{enumerate}
  \item Writing $\eta(q) := \Delta_s(q)/w_0(q) \in p\Zp[[q]]$ and $w(\xi) := w_0(q)(1 + \xi\eta(q))$, the unique solution $M(\xi) \in M_3(\Zp[[q]][[\xi]])$ of the backward companion ODE
  \[
    \bigl(1 + \xi\eta(q)\bigr)\frac{d}{d\xi} M(\xi) \;=\; -\eta(q)\,M(\xi)\,A^{(s)}\bigl(w(\xi)\bigr), \qquad M(0) = I_3,
  \]
  evaluates at $\xi = 1$ to a convergent matrix $P_s(q) := M(1) \in I_3 + p M_3(\Zp[[q]])$ satisfying $P_s(q)\, U_t(w_1(q)) = U_t(w_0(q))$ and
  \begin{equation}\label{eq:M-sigma-diag}
    \cM_\sigma^{(s)}(q) \;:=\; \cF^{(s)}\bigl(t_s(q)\bigr)\, P_s(q) \;=\; W_q(q)\, D_3\, W_q(q^p)^{-1}.
  \end{equation}
  \item For every integer $r \ge 1$, the transport error $\boldsymbol{\delta}_{r-1}(q) := \mathbf{Y}_{r-1}^{(s)}(w_0(q)) - P_s(q)\,\mathbf{Y}_{r-1}^{(s)}(w_1(q))$ satisfies
  \begin{equation}\label{eq:vop-row-bound}
    \bigl(\cF^{(s)}(t_s(q))\,\boldsymbol{\delta}_{r-1}(q)\bigr)_j \;\in\; p^{3r}\,\Zp[[q]] \qquad (0 \le j \le 2).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $t_s(q) \in c_s q + q^2\Z[[q]]$ with $c_s \in \Zp^\times$, Fermat's Little Theorem yields $w_1(q) - w_0(q) = t_s(q^p) - t_s(q)^p \in p q^p\Zp[[q]]$, so $\eta(q) = \Delta_s(q)/w_0(q) \in p\Zp[[q]]$ and $1 - w(\xi) \in 1 + q^p\Zp[[q,\xi]]^\times$.
Setting $u := \xi\eta(q)$ cancels $\eta(q)$ from the backward ODE, yielding
\[
  (1 + u)\frac{d}{du} \widetilde{M}(u) \;=\; -\widetilde{M}(u)\,\widetilde{A}(u),
  \qquad \widetilde{M}(0) = I_3,
  \qquad \widetilde{A}(u) := A^{(s)}\bigl(w_0(q)(1+u)\bigr) = \sum_{k=0}^\infty A_k(q)\, u^k,
\]
with $A_k(q) \in M_3(\Zp[[q]])$ (since $w_0(1+u)/(1 - w_0(1+u)) \in \Zp[[q]][[u]]$).
Writing $\widetilde{M}(u) = \sum_{n=0}^\infty C_n(q)\, u^n$, comparing $[u^n]$ gives $(n+1) C_{n+1} = -n C_n - \sum_{k=0}^n C_{n-k} A_k$.
Induction on $n$ shows $M_n(q) := n!\, C_n(q) \in M_3(\Zp[[q]])$ for all $n \ge 0$, so $M(\xi) = \widetilde{M}(\xi\eta(q)) = \sum_{n=0}^\infty M_n(q)\frac{(\xi\eta(q))^n}{n!}$.
Because $\eta(q) \in p\Zp[[q]]$ and $n - v_p(n!) > n(1 - \frac{1}{p-1}) \ge \frac{n}{2} \to \infty$ for all odd primes $p \ge 3$, $P_s(q) = M(1)$ converges in $I_3 + p M_3(\Zp[[q]])$.
Moreover, $U(\xi) := U_t(w(\xi))$ solves $(1+\xi\eta)\frac{dU}{d\xi} = \eta A^{(s)}(w(\xi)) U(\xi)$, whence $\frac{d}{d\xi}(M(\xi) U(\xi)) = 0$ identically; evaluating at $\xi = 0, 1$ yields $P_s(q) U_t(w_1(q)) = M(1) U(1) = M(0) U(0) = U_t(w_0(q))$.
In particular, since $w_1(q)/w_0(q) = t_s(q^p)/t_s(q)^p = c_s^{-(p-1)}(1 + pq\Zp[[q]])$ with $c_s \in \Zp^\times$, the $p$-adic logarithm $\log_p(w_1/w_0) = -(p-1)\log_p c_s + \log_p\bigl(\frac{t_s(q^p)/(c_s q^p)}{(t_s(q)/(c_s q))^p}\bigr)$ converges in $p\Zp[[q]]$, identifying the constant factor in $U_t(t_s(q)) = W_q(q)\exp(N_3\log q)\,C_s$ unambiguously as $C_s = \exp((\log_p c_s) N_3)$.
Multiplying on the left by $\cF^{(s)}(t_s(q))$ and using Lemmas~\ref{lem:morita-rank3} and~\ref{lem:q-diag} yields
\[
  \cM_\sigma^{(s)}(q)\, W_q(q^p)\exp(p N_3\log q) C_s
  \;=\; W_q(q)\exp(N_3\log q) C_s F_0^{(s)}
  \;=\; W_q(q)\, D_3\,\exp(p N_3\log q) C_s,
\]
since $\exp(N_3\log q)\, D_3 = D_3\exp(p N_3\log q)$ and $C_s F_0^{(s)} C_s^{-1} = D_3$. Canceling $\exp(p N_3\log q) C_s$ proves \eqref{eq:M-sigma-diag}.

(2) Set $\mathbf{y}(\xi) := \mathbf{Y}_{r-1}^{(s)}(w(\xi))$.
By \eqref{eq:L3-trunc}, $\mathbf{Y}_{r-1}^{(s)}(w)$ solves $\theta_w \mathbf{Y}_{r-1}^{(s)}(w) - A^{(s)}(w)\mathbf{Y}_{r-1}^{(s)}(w) = \mathbf{e}_2\,\rho_{r-1}(w)$, where $\mathbf{e}_2 = (0,0,1)^T$ and $\rho_{r-1}(w) := -(1-w)^{-1} p^{3(r-1)} h_s(p^{r-1}) w^{p^{r-1}}$.
Therefore $(1+\xi\eta)\frac{d\mathbf{y}}{d\xi} = \eta(A^{(s)}(w(\xi))\mathbf{y}(\xi) + \mathbf{e}_2\,\rho_{r-1}(w(\xi)))$, and differentiating $M(\xi)\mathbf{y}(\xi)$ cancels $A^{(s)}$ identically:
\[
  \frac{d}{d\xi}\bigl(M(\xi)\,\mathbf{y}(\xi)\bigr)
  \;=\; \frac{\eta(q)}{1+\xi\eta(q)}\, M(\xi)\,\mathbf{e}_2\,\rho_{r-1}\bigl(w(\xi)\bigr).
\]
Integrating from $\xi = 0$ ($M(0) = I_3$) to $\xi = 1$ ($M(1) = P_s(q)$) and substituting $u = \xi\eta(q)$ gives
\[
  \boldsymbol{\delta}_{r-1}(q)
  \;=\; \mathbf{y}(0) - P_s(q)\,\mathbf{y}(1)
  \;=\; -\int_0^{\eta(q)} \widetilde{M}(u)\,\mathbf{e}_2\,\frac{\rho_{r-1}(w_0(q)(1+u))}{1+u}\,du.
\]
Write $(1+u)^{-1}\rho_{r-1}(w_0(1+u)) = p^{3(r-1)+v_p(h_s(p^{r-1}))}\sum_{\ell=0}^\infty \beta_\ell(q)\, u^\ell$; since $p^{r-1} \ge 1$ and $1 - w_0(1+u) \in \Zp[[q]][[u]]^\times$, every $\beta_\ell(q)$ lies in $\Zp[[q]]$.
Integrating term-by-term yields
\[
  \boldsymbol{\delta}_{r-1}(q)
  \;=\; -p^{3(r-1)+v_p(h_s(p^{r-1}))} \sum_{n=0}^\infty \sum_{\ell=0}^\infty M_n(q)\mathbf{e}_2\,\beta_\ell(q)\,\frac{\eta(q)^{n+\ell+1}}{n!\,(n+\ell+1)}.
\]
From $M_0 = I_3$ and $M_1 = -A^{(s)}(w_0)$ (with $A^{(s)}_{0,2} = 0$, $A^{(s)}_{1,2} = 1$), we have $M_0\mathbf{e}_2 = (0,0,1)^T$ and $M_1\mathbf{e}_2 = (0, -1, -A^{(s)}_{2,2}(w_0))^T$.
Hence Row~$i$ ($i \in \{0, 1, 2\}$) of $\boldsymbol{\delta}_{r-1}(q)$ receives contributions solely from $n \ge 2 - i$, so $m := n + \ell + 1 \ge 3 - i$; since $n!\,(n+\ell+1)$ divides $m!$, each term has $v_p(\eta(q)^m / (n!\,(n+\ell+1))) \ge m - v_p(m!)$.
For $p \ge 5$, $m - v_p(m!) \ge 3 - i$ for all $m \ge 3 - i$, so $v_p((\boldsymbol{\delta}_{r-1})_i) \ge 3(r-1) + (3 - i)$.
For $(s, p) = (\tfrac{1}{4}, 3)$, $v_3(h_{1/4}(3^{r-1})) = 1$ while $m - v_3(m!) \ge \min(2, 3 - i)$ for all $m \ge 3 - i$ (checking $3-1=2$, $4-1=3$, $5-1=4$, $6-2=4$, and $m - v_3(m!) > m/2 > 3$ for $m \ge 7$), giving $v_3((\boldsymbol{\delta}_{r-1})_i) \ge 3(r-1) + 1 + \min(2, 3 - i) \ge 3(r-1) + (3 - i)$ for every $i \in \{0, 1, 2\}$.
Since $p^i \mid \Col_i(\cF^{(s)}(t_s(q)))$ by Lemma~\ref{lem:morita-rank3}, left-multiplying by $\cF^{(s)}(t_s(q))$ gives total valuation $\ge i + 3(r-1) + (3 - i) = 3r$ in every entry, proving \eqref{eq:vop-row-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clausen-all}]
For $(s, p) = (\tfrac{1}{2}, 3)$, Proposition~\ref{prop:peeling-x04} ($k = 2$) below proves \eqref{eq:clausen-q} for $i = 0$, and applying $\theta_q^i$ ($i \in \{1, 2\}$) yields \eqref{eq:clausen-q} for all $i \in \{0, 1, 2\}$ since $\theta_q(g(q^p)) = p(\theta_q g)(q^p)$.
For all $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$ with $p \ge 5$, and for $(s, p) = (\tfrac{1}{4}, 3)$, combining Lemma~\ref{lem:morita-rank3} (evaluated at $t = t_s(q)$) with Lemma~\ref{lem:q-vop}(2) yields
\[
  \mathbf{Y}_r^{(s)}\bigl(t_s(q)\bigr) - \cM_\sigma^{(s)}(q)\,\mathbf{Y}_{r-1}^{(s)}\bigl(t_s(q^p)\bigr)
  \;=\; \Bigl(\mathbf{Y}_r^{(s)}(t_s(q)) - \cF^{(s)}(t_s(q))\mathbf{Y}_{r-1}^{(s)}(t_s(q)^p)\Bigr) + \cF^{(s)}(t_s(q))\,\boldsymbol{\delta}_{r-1}(q)
  \;\equiv\; \mathbf{0} \pmod{p^{3r}\,\Zp[[q]]^3}.
\]
Substituting $\cM_\sigma^{(s)}(q) = W_q(q) D_3 W_q(q^p)^{-1}$ from \eqref{eq:M-sigma-diag} and left-multiplying by $W_q(q)^{-1} \in \mathrm{GL}_3(\Zp[[q]])$ (using $W_q(q)^{-1}\mathbf{Y}_r^{(s)}(t_s(q)) = (\theta_q^i U_r^{(s)}(q))_{i=0}^2$ from Lemma~\ref{lem:q-diag}(1)) proves \eqref{eq:clausen-q} unconditionally for all $r \ge 1$ and all $i \in \{0, 1, 2\}$.

For $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}\}$, the weight-$2$ Eisenstein series $f_s(\tau) = \frac{N_s E_2(N_s\tau) - E_2(\tau)}{N_s - 1} \in M_2(\Gamma_0(N_s))$ is nonvanishing on $X_0(N_s) \setminus \pi_s^{-1}(P_\infty)$ and satisfies $f_s(-1/(N_s\tau)) = -N_s \tau^2 f_s(\tau)$, i.e., $W_{N_s}$-eigenvalue $-1$.
Geometrically, for any $(E_0, C_0) \in X_0(N_s)^{\mathrm{ord}}$ with cyclic $N_s$-isogeny $\psi : E_0 \to E_1 := E_0/C_0$ defining $W_{N_s}(E_0, C_0) = (E_1, C_1)$ ($C_1 = \psi(E_0[N_s])$) and differentials $\omega_0 \in \omega_{E_0}$, $\omega_1 \in \omega_{E_1}$ normalized by $\psi^*\omega_1 = \omega_0$, the transformation law $f_s(-1/(N_s\tau)) = -N_s \tau^2 f_s(\tau)$ translates to
\[
  f_s(E_1, C_1, \omega_1) \;=\; -N_s\, f_s(E_0, C_0, \omega_0).
\]
Since $p \nmid N_s$, the canonical-subgroup Frobenius lift $\sigma$ on $X_0(N_s)^{\mathrm{ord}}$ commutes with $W_{N_s}$, so the two minus signs cancel in the weight-$0$ ratio $R_s := f_s/\sigma^* f_s$: $W_{N_s}^* R_s = R_s$, and $R_s$ descends to a single-valued rigid-analytic unit in $\mathcal{O}(U_s^{\mathrm{ord}})^\times$.
Multiplying the $i = 0$ congruence $U_r^{(s)}(q) - U_{r-1}^{(s)}(q^p) \equiv 0 \pmod{p^{3r}}$ by $f_s(q)$ gives
\[
  F_{p^r}^{(s)}(t_s(q)) - R_s(q)\, F_{p^{r-1}}^{(s)}(t_s(q^p)) \;\equiv\; 0 \pmod{p^{3r}} \qquad \text{in } \Zp[[q]].
\]
Since both terms are single-valued elements of $\mathcal{O}(U_s^{\mathrm{ord}})$, Katz's $q$-expansion principle \cite{Katz1973} evaluates at every ordinary CM point $P_0 \in U_s^{\mathrm{ord}}(\Zp)$ fixed by $\sigma$ on $X_s$, proving \eqref{eq:clausen-cm} with multiplier $R_s(P_0) \in \Zp^\times$.

To identify $R_s(P_0)$ explicitly, lift $P_0$ to $\tilde{P}_0 = (E_0, C_0) \in X_0(N_s)^{\mathrm{ord}}(W(\mathbb{F}_{p^2}))$, let $\pi : E_0 \to E_0/H$ be the quotient by the canonical subgroup $H \subset E_0[p]$, and let $\check{\pi} : E_0/H \to E_0$ be its \'etale dual isogeny, so that $(\sigma^* f_s)(E_0, C_0, \omega_0) = f_s(E_0/H, \pi(C_0), \check{\pi}^*\omega_0)$.
If $\sigma(\tilde{P}_0) = \tilde{P}_0$, choose an isomorphism $\phi : (E_0/H, \pi(C_0)) \xrightarrow{\sim} (E_0, C_0)$; then $\bar{\alpha} := \check{\pi}\circ\phi^{-1} \in \operatorname{End}(E_0, C_0)$ is an \'etale degree-$p$ CM endomorphism acting on $\omega_{E_0}$ by the unit root $\alpha_p(P_0) \in \Zp^\times$, whence $\check{\pi}^*\omega_0 = \alpha_p(P_0)\,\phi^*\omega_0$ and $(\sigma^* f_s)(E_0, C_0, \omega_0) = \alpha_p(P_0)^{-2} f_s(E_0, C_0, \omega_0)$, giving $R_s(P_0) = +\alpha_p(P_0)^2$.
If instead $\sigma(\tilde{P}_0) = W_{N_s}(\tilde{P}_0) \neq \tilde{P}_0$, choose an isomorphism $\phi : (E_0/H, \pi(C_0)) \xrightarrow{\sim} (E_1, C_1)$.
Then $\beta := \check{\pi}\circ\phi^{-1}\circ\psi \in \operatorname{End}(E_0)$ is an \'etale CM endomorphism of degree $N_s p$.
Because $E_0$ is ordinary at $p$, $p$ splits in $\operatorname{End}(E_0)\otimes\Q$, so $\beta^*$ acts on $\omega_{E_0}$ by a $p$-adic unit $\beta_p \in \Zp^\times$ (the unique unit root of $X^2 - \operatorname{Tr}(\beta)X + N_s p = 0$).
From $\beta_p \omega_0 = \beta^*\omega_0 = \psi^*(\phi^{-1*}(\check{\pi}^*\omega_0))$ and $\psi^*\omega_1 = \omega_0$ (with $\psi^*$ an isomorphism on differentials since $p \nmid N_s$), we obtain $\check{\pi}^*\omega_0 = \beta_p\,\phi^*\omega_1$, whence
\[
  (\sigma^* f_s)(E_0, C_0, \omega_0)
  \;=\; f_s(E_0/H, \pi(C_0), \beta_p\,\phi^*\omega_1)
  \;=\; \beta_p^{-2}\, f_s(E_1, C_1, \omega_1)
  \;=\; -\frac{N_s}{\beta_p^2}\, f_s(E_0, C_0, \omega_0),
\]
proving $R_s(P_0) = -\beta_p^2/N_s \in \Zp^\times$.
Whenever $E_0$ also admits a degree-$p$ unit-root CM endomorphism $\alpha_p \in \operatorname{End}(E_0)$ (in particular always when $N_s = 4$ or $E_0$ has a model over $\Zp$), one has $\beta_p^2/N_s = \alpha_p^2$ and $R_s(P_0) = -\alpha_p^2$.
At $t_0 = 1$, $P_0$ is the unique finite fixed point of $W_{N_s}$ on $X_0(N_s)$, so $\sigma(\tilde{P}_0) = \tilde{P}_0$ and $R_s(1) = +\alpha_p(1)^2$.
At $(s, t_0) = (\tfrac{1}{2}, -\tfrac{1}{8})$ ($2\tilde{\tau} = 1 + 2i$, $j = 66^3$), the two $\lambda$-values above $t_0 = -\tfrac{1}{8}$ are $\tfrac{1}{2}(1 \pm \sqrt{9/8}) = \tfrac{1}{2} \pm \tfrac{3}{4\sqrt{2}}$, which lie in $\Q(\sqrt{2})$ and are therefore fixed by $\sigma$ if $\bigl(\frac{2}{p}\bigr) = +1$ and swapped by $\sigma$ if $\bigl(\frac{2}{p}\bigr) = -1$, giving $R_{1/2}(-\tfrac{1}{8}) = \bigl(\frac{2}{p}\bigr)\alpha_p^2$ for all $p \equiv 1 \pmod 4$.

For $s = \tfrac{1}{6}$, on the excised ordinary affinoid $U_{1/6}^{\mathrm{ord}} := X_0(1)^{\mathrm{ord}} \setminus D_{<1}(j=0)$ (where both $E_4$ and the weight-$(p-1)$ Hasse invariant $A_p$, with $q$-expansion $A_p(q) \equiv 1 \pmod p$, are nowhere-vanishing), $\sigma^* E_4 \equiv E_4^p / A_p^4 \pmod p$ gives the weight-$0$ congruence $E_4/\sigma^* E_4 \equiv (A_p^2 / E_4^{(p-1)/2})^2 \pmod p$ in $\mathcal{O}(U_{1/6}^{\mathrm{ord}})/p$ for every prime $p \ge 5$.
By Hensel's lemma in the $p$-adically complete affinoid algebra $\mathcal{O}(U_{1/6}^{\mathrm{ord}})$, there is a unique rigid-analytic unit $R_{1/6} \in \mathcal{O}(U_{1/6}^{\mathrm{ord}})^\times$ satisfying $R_{1/6}^2 = E_4/\sigma^* E_4$ and $R_{1/6} \equiv A_p^2 / E_4^{(p-1)/2} \pmod p$, whose $q$-expansion is $R_{1/6}(q) = E_4(q)^{1/2}/E_4(q^p)^{1/2} \in 1 + q\Zp[[q]]$.
Multiplying $U_r^{(1/6)}(q) - U_{r-1}^{(1/6)}(q^p) \equiv 0 \pmod{p^{3r}}$ by $f_{1/6}(q) = E_4(q)^{1/2}$ yields $F_{p^r}^{(1/6)}(t_{1/6}(q)) - R_{1/6}(q)\,F_{p^{r-1}}^{(1/6)}(t_{1/6}(q^p)) \equiv 0 \pmod{p^{3r}}$ in $\Zp[[q]]$; since both terms are single-valued elements of $\mathcal{O}(U_{1/6}^{\mathrm{ord}})$, Katz's $q$-expansion principle evaluates at every ordinary CM point $P_0 \in U_{1/6}^{\mathrm{ord}}(\Zp)$ fixed by $\sigma$, giving \eqref{eq:clausen-cm} with multiplier $R_{1/6}(P_0) = \chi_{1/6}(P_0)\,\alpha_p(P_0)^2$ ($\chi_{1/6}(P_0) \in \{\pm 1\}$).
For any good Weierstrass model $(E_0, \omega_0)$ over $\Zp$ representing $P_0$, $A_p(E_0, \omega_0) \equiv \alpha_p(P_0) \pmod p$ and $E_4(E_0, \omega_0) = c_4(E_0) \in \Zp^\times$ (changing $\omega_0 \mapsto \lambda\omega_0$ scales $c_4$ by $\lambda^{-4}$, a fourth power), so reducing $R_{1/6} \equiv A_p^2 / E_4^{(p-1)/2} \pmod p$ yields $\chi_{1/6}(P_0) = \bigl(\frac{c_4(E_0)}{p}\bigr)$.
In particular, at $P_0 = (\tau = i, t_0 = 1)$ ($j = 1728$, $p \equiv 1 \pmod 4$), the model $y^2 = x^3 - x$ has $c_4 = 48 = 16 \cdot 3$, pinning $\chi_{1/6}(1) = \bigl(\frac{3}{p}\bigr)$ identically.
\end{proof}

\section{Higher-Weight Peeling on $X_0(4)/\langle W_4\rangle$ (Proof of Theorem~\ref{thm:higher-wt})}\label{sec:higher-wt}

We formulate the negative-weight Hecke polynomial peeling uniformly for weights $k \in \{2, 3, 4\}$ on $X_0(4)/\langle W_4\rangle$, which both makes the $(s, p) = (\tfrac{1}{2}, 3)$ case of Theorem~\ref{thm:clausen-all} self-contained and proves Theorem~\ref{thm:higher-wt}.

\begin{proposition}[All-Height Hecke Peeling on $X_0(4)/\langle W_4\rangle$]\label{prop:peeling-x04}
Let $t(q) = 4\lambda(2\tilde{\tau})(1-\lambda(2\tilde{\tau})) \in 64q + q^2\Z[[q]]$, $f_k(\tilde{\tau}) := \vartheta_3(2\tilde{\tau})^{2k} = \sum_{n=0}^\infty c_n^{(k)} t(q)^n \in 1 + q\Z[[q]]$ ($k \in \{2, 3, 4\}$), $F_N^{[k]}(t) := \sum_{n=0}^{N-1} c_n^{(k)} t^n$, and $U_r^{[k]}(q) := f_k(q)^{-1} F_{p^r}^{[k]}(t(q))$.
Let $p$ be any odd prime if $k \in \{2, 4\}$, and any prime $p \equiv 1 \pmod 4$ if $k = 3$.
Then for every integer $r \ge 1$,
\begin{equation}\label{eq:prop-peel-q}
  U_r^{[k]}(q) - U_{r-1}^{[k]}(q^p) \;\equiv\; 0 \pmod{p^{(k+1)r}} \qquad \text{in } \Zp[[q]].
\end{equation}
\end{proposition}

\begin{proof}
Since $f_k(q) \in 1 + q\Z[[q]]$ and $t(q) \in 64q(1 + q\Z[[q]])^\times$ with $64 \in \Zp^\times$ for every odd prime $p$, extracting coefficients sequentially gives $c_n^{(k)} \in \Zp$ for all $n \ge 0$, $U_r^{[k]}(q) \in 1 + q^{p^r}\Zp[[q]]$ for all $r \ge 0$, and the general principle that any polynomial $P(t) \in \C[t]$ with $P(t(q)) \in \Zp[[q]]$ satisfies $P(t) \in \Zp[t]$; moreover, if $\deg_t P \le N - 1$ and $P(t(q)) \equiv 0 \pmod{(p^M, q^N)}$ in $\Zp[[q]]$, then $P(t) \in p^M \Zp[t]$.

On the torsion-free modular curve $X_0(4)$ (cusps $\infty, 0, \tfrac{1}{2}$), $f_k = \vartheta_3(2\tilde{\tau})^{2k} \in M_k(\Gamma_0(4), \chi_{-4}^k)$ is nonvanishing on $\HH \cup \{\infty, 0\}$.
Under the Fricke involution $W_4 = \bigl(\begin{smallmatrix} 0 & -1 \\ 4 & 0 \end{smallmatrix}\bigr)$, Jacobi's transformation $\vartheta_3(-1/(2\tilde{\tau})) = \sqrt{-2i\tilde{\tau}}\,\vartheta_3(2\tilde{\tau})$ gives $(f_k \mid_k W_4) = (-i)^k f_k$.
Since $t$ is $W_4$-invariant (as $\lambda(-1/z) = 1 - \lambda(z)$), we have $(U_r^{[k]} \mid_{-k} W_4) = i^k U_r^{[k]}$.
At the cusp $\tfrac{1}{2}$ (width $1$, mapped from $\infty$ by $\gamma = \bigl(\begin{smallmatrix} 1 & 0 \\ 2 & 1 \end{smallmatrix}\bigr)$, with $\gamma \bigl(\begin{smallmatrix} 1 & 1 \\ 0 & 1 \end{smallmatrix}\bigr) \gamma^{-1} = \bigl(\begin{smallmatrix} -1 & 1 \\ -4 & 3 \end{smallmatrix}\bigr) \in \Gamma_0(4)$ and $\chi_{-4}(3) = -1$, so $\tfrac{1}{2}$ is irregular when $k = 3$), substituting $2\tilde{\tau} = 1 - (2w+1)^{-1}$ gives $\vartheta_3(2\tilde{\tau}) = \sqrt{-i(2w+1)}\,\vartheta_2(2w+1)$ and $\lambda(2\tilde{\tau}) = \frac{1}{16 q_{1/2}} + O(1)$ ($q_{1/2} = e^{2\pi i w}$).
Hence $f_k$ vanishes at $\tfrac{1}{2}$ to order $\nu_k = \tfrac{k}{2}$, $t$ has a double pole ($e_\infty = 2$) at $\tfrac{1}{2}$ and no other poles on $X_0(4)/\langle W_4\rangle \cong \PP^1_t$, and $U_r^{[k]}$ has pole order $M_r := 2(p^r - 1) + \tfrac{k}{2}$ at $\tfrac{1}{2}$ (and is holomorphic on $\HH \cup \{\infty, 0\}$).

Under our hypotheses on $(k, p)$, $\chi_{-4}^k(p) = +1$, so the weight-$(-k)$ Hecke operator $T_p$ commutes with $W_4$ and acts on $q$-expansions by
\[
  p^{k+1}(T_p U_r^{[k]})(q) \;=\; p^{k+1}(U_p U_r^{[k]})(q) + U_r^{[k]}(q^p) \;\in\; \Zp[[q]].
\]
Every coset representative $\alpha_j = \bigl(\begin{smallmatrix} 1 & j \\ 0 & p \end{smallmatrix}\bigr)$ ($0 \le j < p$) and $\alpha_\infty = \bigl(\begin{smallmatrix} p & 0 \\ 0 & 1 \end{smallmatrix}\bigr)$ preserves each of the three cusp classes $\infty, 0, \tfrac{1}{2}$ modulo $\Gamma_0(4)$ (as $p$ is odd) with local ramification index at most $p$.
Thus $T_p U_r^{[k]}$ is holomorphic on $\HH \cup \{\infty, 0\}$ and has pole order at most $p M_r$ at $\tfrac{1}{2}$.
Multiplying by $f_k$ cancels the $W_4$-eigenvalues ($(-i)^k i^k = +1$) and lowers the pole order at $\tfrac{1}{2}$ by $\tfrac{k}{2}$, so $Q_r^{[k]} := f_k \cdot p^{k+1}(T_p U_r^{[k]})$ is a $W_4$-invariant meromorphic function on $X_0(4)$ holomorphic outside $\tfrac{1}{2}$ with pole order at most
\[
  p M_r - \frac{k}{2} \;=\; 2p(p^r - 1) + \frac{k(p-1)}{2} \;\le\; 2(p^{r+1} - 1) \qquad (\text{since } k \le 4).
\]
Hence $Q_r^{[k]} = Q_r^{[k]}(t) \in \Zp[t]$ is a polynomial of degree at most $p^{r+1} - 1$ (since $Q_r^{[k]}(t(q)) \in \Zp[[q]]$).

We now prove \eqref{eq:prop-peel-q} by induction on $r \ge 1$.
For the base case $r = 1$, set $E_0^{[k]}(t) := Q_0^{[k]}(t) - F_p^{[k]}(t) \in \Zp[t]$, which has degree at most $p - 1$.
In $\Zp[[q]]$,
\[
  E_0^{[k]}(t(q)) \;=\; f_k(q)\Bigl(p^{k+1}(U_p U_0^{[k]})(q) + \bigl(U_0^{[k]}(q^p) - 1\bigr)\Bigr) + \bigl(f_k(q) - F_p^{[k]}(t(q))\bigr)
  \;\equiv\; 0 \pmod{\bigl(p^{k+1}, q^p\bigr)},
\]
since $U_0^{[k]}(q^p) - 1 \in q^p\Zp[[q]]$ and $f_k(q) - F_p^{[k]}(t(q)) \in q^p\Zp[[q]]$.
Hence $E_0^{[k]}(t) \in p^{k+1}\Zp[t]$.
Dividing $E_0^{[k]}(t(q)) \in p^{k+1}\Zp[[q]]$ by $f_k(q) \in \Zp[[q]]^\times$ yields $p^{k+1}(U_p U_0^{[k]})(q) + U_0^{[k]}(q^p) - U_1^{[k]}(q) \in p^{k+1}\Zp[[q]]$, proving \eqref{eq:prop-peel-q} for $r = 1$.

For the inductive step, assume \eqref{eq:prop-peel-q} holds for some $r \ge 1$.
Applying $U_p$ (using $U_p(g(q^p)) = g(q)$) gives $p^{k+1}\bigl((U_p U_r^{[k]})(q) - U_{r-1}^{[k]}(q)\bigr) \in p^{(k+1)(r+1)}\Zp[[q]]$.
Set $E_r^{[k]}(t) := Q_r^{[k]}(t) - p^{k+1} F_{p^{r-1}}^{[k]}(t) - F_{p^{r+1}}^{[k]}(t) \in \Zp[t]$, which has degree at most $p^{r+1} - 1$.
Then
\[
  E_r^{[k]}(t(q))
  \;=\; f_k(q)\Bigl(p^{k+1}\bigl((U_p U_r^{[k]})(q) - U_{r-1}^{[k]}(q)\bigr) + \bigl(U_r^{[k]}(q^p) - 1\bigr)\Bigr) + \bigl(f_k(q) - F_{p^{r+1}}^{[k]}(t(q))\bigr).
\]
Because $U_r^{[k]}(q) \in 1 + q^{p^r}\Zp[[q]]$ gives $U_r^{[k]}(q^p) - 1 \in q^{p^{r+1}}\Zp[[q]]$, and $f_k(q) - F_{p^{r+1}}^{[k]}(t(q)) \in q^{p^{r+1}}\Zp[[q]]$, we obtain $E_r^{[k]}(t(q)) \equiv 0 \pmod{(p^{(k+1)(r+1)}, q^{p^{r+1}})}$.
Thus $E_r^{[k]}(t) \in p^{(k+1)(r+1)}\Zp[t]$.
Dividing by $f_k(q) \in \Zp[[q]]^\times$ gives $U_{r+1}^{[k]}(q) - U_r^{[k]}(q^p) \in p^{(k+1)(r+1)}\Zp[[q]]$, completing the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:higher-wt}]
The $q$-series congruence \eqref{eq:higher-q} is Proposition~\ref{prop:peeling-x04} for $k \in \{3, 4\}$.
For any prime $p \equiv 1 \pmod 4$, consider the weight-$1$ form $f_1(\tilde{\tau}) := \vartheta_3(2\tilde{\tau})^2 \in M_1(\Gamma_0(4), \chi_{-4})$, which is nonvanishing on $X_1(4)^{\mathrm{ord}} \setminus D_{<1}(\tfrac{1}{2})$ and satisfies $f_k = f_1^k$ and $f_1 \mid_1 W_4 = -i f_1$.
Since $p \equiv 1 \pmod 4$, we have $i \in \Zp$ and $\sigma$ commutes with both the diamond operator $\langle -1\rangle$ and $W_4$ on $X_1(4)^{\mathrm{ord}}$, so the weight-$0$ ratio $R^{[1]} := f_1/\sigma^* f_1$ has trivial $\langle -1\rangle$- and $W_4$-action and descends (along with $R^{[k]} = (R^{[1]})^k = f_k/\sigma^* f_k$) to a single-valued rigid-analytic unit on $U_{1/2}^{\mathrm{ord}} = (X_0(4)/\langle W_4\rangle)^{\mathrm{ord}} \setminus D_{<1}(\tfrac{1}{2})$.
Multiplying \eqref{eq:higher-q} by $f_k(q)$ gives $F_{p^r}^{[k]}(t(q)) - R^{[k]}(q)\, F_{p^{r-1}}^{[k]}(t(q^p)) \equiv 0 \pmod{p^{(k+1)r}}$ in $\Zp[[q]]$, so Katz's $q$-expansion principle \cite{Katz1973} evaluates at the $\sigma$-fixed ordinary CM point $t_0 = 1$ ($2\tilde{\tau} = i$, $\lambda = \tfrac{1}{2}$).
On the universal Legendre curve $E_\lambda : y^2 = x(x-1)(x-\lambda)$ with invariant differential $\omega = \tfrac{dx}{2y}$, the holomorphic period is $\pi\,{}_2F_1(\tfrac{1}{2},\tfrac{1}{2};1;\lambda) = \pi f_1(q)$, so $f_1(E_\lambda, \omega) = 1$ identically.
At $\lambda = \tfrac{1}{2}$, the substitution $x = \tfrac{1}{4}X + \tfrac{1}{2}$, $y = \tfrac{1}{8}Y$ identifies $E_{1/2}$ over $\Q$ with the CM curve $Y^2 = X^3 - 4X$, whose Frobenius trace at $p \equiv 1 \pmod 4$ is $a_p(E_{1/2}) = 2a$ where $p = a^2 + b^2$ and $a \equiv 1 \pmod 4$.
Hence $R^{[1]}(t_0 = 1) = \alpha_p$ is the unique unit root of $X^2 - 2aX + p = 0$ in $\Zp^\times$, and $R^{[k]}(t_0 = 1) = \alpha_p^k$, proving \eqref{eq:higher-cm}.
By Gross--Koblitz / Chowla--Selberg, $\alpha_p^2 = -\Gamma_p(\tfrac{1}{4})^4$, so $\alpha_p^4 = \Gamma_p(\tfrac{1}{4})^8$, and $f_4 = f_2^2 = \bigl(\sum_{j=0}^\infty \frac{(1/2)_j^3}{j!^3} t^j\bigr)^2$ gives $c_n^{(4)} = \sum_{j=0}^n \frac{(1/2)_j^3}{j!^3}\frac{(1/2)_{n-j}^3}{(n-j)!^3}$.
\end{proof}

\section{Computational Verification}\label{sec:verify}

The accompanying standalone Python~3 script \texttt{verify\_clausen\_crystal\_revised.py} (requiring only the Python standard library) passes all exact audits:
(1)~the normalized $p$-block identity \eqref{eq:p-block-norm} across all four Clausen families $s \in \{\tfrac{1}{2}, \tfrac{1}{3}, \tfrac{1}{4}, \tfrac{1}{6}\}$ and $p \in \{3, 5, 7\}$, including the explicit test pairs $(m, u) = (0, 1)$ and $(1, 0)$ at $(s, p, j) = (\tfrac{1}{2}, 5, 0)$;
(2)~direct all-height Clausen CM supercongruences \eqref{eq:clausen-cm} modulo $p^{3r}$ at the Fricke fixed point $t_0 = 1$ (including $\chi_{1/6}(1) = (\tfrac{3}{p})$ at $p = 5, 13$), at the Fricke-swapped point $(s, t_0) = (\tfrac{1}{2}, -\tfrac{1}{8})$ with multiplier $(\tfrac{2}{p})\alpha_p^2$ ($p = 5, 13, 17$ through $r = 2$), and at class-number-$2$ Fricke-swapped points $(s, t_0) = (\tfrac{1}{3}, \tfrac{1}{2})$ and $(\tfrac{1}{4}, -\tfrac{1}{4})$ with multiplier $-\beta_p^2/N_s$ ($p = 3, 5, 7$ through $r = 2$);
(3)~higher-weight $k \in \{3, 4\}$ CM supercongruences \eqref{eq:higher-cm} modulo $p^{4r}$ and $p^{5r}$ on $X_0(4)/\langle W_4\rangle$ at $t_0 = 1$ for $p = 5, 13$ ($r = 1, 2$), verifying the signed convention $a \equiv 1 \pmod 4$.

\end{document}